\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Generic nonsolvability for tropical Monge--Amp\`ere equations}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Generic Nonsolvability and Variational Defects for Tropical Monge--Amp\`ere Equations},
  pdfkeywords={Tropical Monge--Amp\`ere equations, variational solutions, Jensen measures, total variation, nonsolvability}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\MA}{\operatorname{MA}}

\newcommand{\CPSH}{\operatorname{CPSH}}

\newcommand{\Span}{\operatorname{span}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\boldsymbol\partial\overline{\boldsymbol\partial}}

\newcommand{\Reg}{\mathcal R}
\newcommand{\Adm}{\mathcal P}
\newcommand{\Meas}{\mathcal M_V}
\newcommand{\Image}{\mathcal I}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Prob}{\operatorname{Prob}}
\newcommand{\Fibre}{\mathcal F}
\newcommand{\out}{R_\omega}
\newcommand{\one}{\mathbf 1}
\allowdisplaybreaks[2]
\begin{document}
\title{Generic Nonsolvability and Variational Defects\\ for Tropical Monge--Amp\`ere Equations}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We study the tropical Monge--Amp\`ere equation for a strongly semipositive form on a connected compact
prek\"ahler tropical variety. Let $U$ be a relatively compact open subset of its open part. If $U$
contains a point $y$ that fails regularity in codimension one, nonsolvable data form a weakly open
dense subset of the nonnegative measures of prescribed mass on $\overline U$. The distance from a
datum $\mu$ to this set in the full variation norm is at most $2\mu(\{y\})$. For solvable data supported
on a fixed compact set avoiding $y$, we can retain a fraction $1-t$ of the input and force a variational
error of at least $ct^d$, where $d$ is the dimension. The added measure may be atomic or smooth in flat
charts. We prove this by describing the inverse fibres of the variational solution map through Jensen
measures. A single fibre can contain an affine copy of all probability measures on an interval. On two
circles meeting at a point, we compute the distance to nonsolvability and exhibit a solvable ball in
total variation.
\end{abstract}


\section{Introduction}\label{sec:intro}

\paragraph{From existence to the size of the image.}
A local obstruction to a Monge--Amp\`ere equation produces measures for which the equation has no
solution. It leaves open what happens near a prescribed \emph{solvable} measure. Can one destroy
solvability by an arbitrarily small perturbation? Does the answer change if the perturbation must preserve
most of the original mass at its original location?

We consider these questions for the tropical Monge--Amp\`ere equation of Amini, Piquerez and Wu (APW)
\cite{APW}. Throughout, $X$ is a connected compact prek\"ahler tropical variety of pure dimension $d\geq1$
with positive integer weights and a rational simplicial polyhedral structure. Let $\omega$ be a strongly
semipositive form, let $X_o$ be the open part of $X$, and set $V=\deg(\omega^d)>0$. We seek a solution of
\begin{equation}\label{eq:ma}
 M(u):=\MA_\omega(u)=(\omega+\dd u)^d=\mu,
 \qquad u\in\Adm:=\CPSH_\omega(X).
\end{equation}
Here $\Adm$ is the class of continuous $\omega$-plurisubharmonic (psh) functions. On $X_o$ the local
condition is that $u+g$ admit a local affine lower support at each point, where $g$ is a local potential
of $\omega$. A datum is a nonnegative Radon measure of mass $V$ compactly supported in $X_o$.

Write $\Reg$ for the locus in $X_o$ that is regular in codimension one in the sense of
\cite[Definition~10.1]{APW}, and put $\Sigma=X_o\setminus\Reg$. The regular models are products of a
$(d-1)$-dimensional linear space with a generalized tropical line. The primitive rays of such a line have
a unique relation up to scale, given by positive balancing. This includes an ordinary line. We call points
of $\Sigma$ \emph{nonregular}. In particular, a branching point can be regular.

APW proved uniqueness up to constants, existence for all data when $\Sigma$ is empty, and nonexistence
when a codimension-two star satisfies their condition (G) \cite[Theorems~8.1, 10.4 and~11.4, Definition~11.1]{APW}. The author's earlier paper
\cite[Theorems~1.2 and~4.12, Corollary~4.8]{LiLocal} establishes the converse to universal
existence. In every neighborhood of a nonregular point it constructs nonsolvable atomic data for
which both the locations and the masses may vary in open sets, as well as nonsolvable smooth densities.

Here we prescribe an arbitrary initial measure, possibly supported far from the nonregular point.
We ask whether each of its neighborhoods in the space of measures contains nonsolvable data.
Weak closedness of the solvable set \cite[Proposition~4.11]{LiLocal} gives openness of its complement
but leaves the density question open. The key additional estimate is
Theorem~\ref{thm:replacement}, which controls how much mass can be retained on a prescribed compact set
while imposing the local obstruction.

\paragraph{Two topologies on the data.}
For a nonempty compact $K\subset X_o$, write $\Meas(K)$ for the data supported in $K$ and $\Image_K$ for
those admitting a solution of \eqref{eq:ma}. Weak convergence is tested against $C(K)$. We use the full
variation norm $\|\sigma\|_{\TV}=|\sigma|(X)$, so moving mass $a$ between disjoint sets costs $2a$. Define
\begin{equation}\label{eq:radius}
 r_K(\mu)=\inf_{\eta\in\Meas(K)\setminus\Image_K}\|\eta-\mu\|_{\TV},
 \qquad \inf\varnothing=+\infty.
\end{equation}
A \emph{regular smooth density} is a finite sum of nonnegative smooth densities compactly supported in
top-dimensional affine chart interiors and extended by zero. We use the same terminology as in
\cite{LiLocal}.

\Needspace{9\baselineskip}
\begin{theorem}[Generic nonsolvability]\label{thm:main}
Let $U\Subset X_o$ be open, $K=\overline U$, and $U\cap\Sigma\ne\varnothing$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The set $\Meas(K)\setminus\Image_K$ is relatively weakly open and dense in $\Meas(K)$. Nonsolvable
finite atomic measures supported in top-dimensional affine chart interiors in $U$ are weakly dense in
$\Meas(K)$. So are nonsolvable measures with regular smooth density compactly supported in $U$.
\item For every $\mu\in\Meas(K)$,
\begin{equation}\label{eq:atom-bound}
 r_K(\mu)\leq 2\inf_{y\in U\cap\Sigma}\mu(\{y\}).
\end{equation}
If $U\cap\Sigma$ is infinite, nonsolvable data form a relatively open dense set also in total variation.
\item Among the data in $\Meas(K)$ giving zero mass to $\Sigma$, nonsolvable data with compact support in
$\Reg$ are dense in total variation, even when $U\cap\Sigma$ consists of one point.
\end{enumerate}
\end{theorem}

For example, a solvable ball of radius $r>0$ in total variation requires an atom of mass at least $r/2$ at
each nonregular point of $U$. Such balls occur. On two unit circles meeting transversely at $p$, with unit
reference mass on each circle, the distance from $2\delta_p$ to nonsolvability is $2$
(Section~\ref{sec:circles}). Yet every weak neighborhood of $2\delta_p$ contains a nonsolvable smooth
density.

\paragraph{The variational defect.}
Let $E$ be the Monge--Amp\`ere energy. The functional $E(v)-\int v\,d\mu$ has a continuous maximizer by
\cite[Proposition~7.4]{APW}. We prove uniqueness modulo constants and uniform stability on fixed compact
supports. Write $u_\mu$ for the normalized maximizer and
\[
 \out(\mu)=M(u_\mu),\qquad
 D(\mu)=\out(\mu)(\Sigma),\qquad e(\mu)=\tfrac12\|\out(\mu)-\mu\|_{\TV}.
\]
We call $\out(\mu)$ the \emph{relaxed output}. The maximizer need not solve \eqref{eq:ma}. For
$\mu\in\Meas(K)$ with $\mu(\Sigma)=0$, domination on $\Reg$ gives
\begin{equation}\label{eq:intro-defect}
 \|\out(\mu)-\mu\|_{\TV}=2D(\mu),\qquad
 \mu\in\Image_K\ \Longleftrightarrow\ D(\mu)=0.
\end{equation}
For inputs charging $\Sigma$ the appropriate test is equality of the two measures. In particular a
solvable measure can itself have positive mass on $\Sigma$.

\Needspace{8\baselineskip}
\begin{theorem}[Small perturbations of a solution]\label{thm:perturb}
Let $U$ be as in Theorem~\ref{thm:main}, fix $y\in U\cap\Sigma$, and let $K_0\subset X_o\setminus\{y\}$ be nonempty and compact. There exist
$c>0$ and a compact $K^+\subset X_o$ containing $K_0$ such that, for every $\mu\in\Image_{K_0}$ and
$0<t<1$, one can find a datum $\eta_t$ with
\begin{equation}\label{eq:perturb}
 \widetilde\mu_t=(1-t)\mu+t\eta_t,\qquad
 \|\widetilde\mu_t-\mu\|_{\TV}\leq 2Vt,\qquad
 D(\widetilde\mu_t)\geq e(\widetilde\mu_t)\geq c\,t^d.
\end{equation}
The measure $\eta_t$ can be chosen finite atomic in flat chart interiors or with regular smooth density,
in either case supported in $K^+\cap\Reg$. If $K_0\subset\overline U$, one may take $K^+=\overline U$ and
$\supp\eta_t\subset U$. For each fixed $t$, finitely many choices of $\eta_t$ of each type suffice
for all $\mu\in\Image_{K_0}$.
\end{theorem}

The initial measure may charge other nonregular points. In that case $D$ alone cannot certify
nonsolvability, which is why the lower bound on $e$ matters. The finite families may depend on $t$,
and the choice within a family may depend on $\mu$. We make no optimality claim for the exponent.

\paragraph{How the mass is retained.}
For a nonempty compact constraint set $C\subset X_o$, let $P_C(b)$ be the largest continuous $\omega$-psh
function bounded above by $b$ on $C$. Given $u\in\Adm$, the inverse fibre on $C$ consists of the data on
$C$ whose variational maximizer is $u$ up to a constant. It is nonempty exactly when $u=P_C(u|_C)$. In
this case the entire fibre is obtained by replacing each unit of $M(u)$ at $x$ by a probability $\lambda$
on $C$ satisfying
\[
 (v-u)(x)\leq\int_C(v-u)\,d\lambda\qquad(v\in\Adm).
\]
At $x\in C$ one may always keep the unit at $x$. This gives the exact least variation cost
$2M(u)(X\setminus C)$ of finding an input in that fibre. At a nonregular point there can be many choices
of $\lambda$. For every open set meeting $\Sigma$, we construct one output whose inverse fibre contains
simplices of arbitrarily large dimension. The inputs in these simplices are nonsolvable finite atomic
measures supported at regular points of the given open set.

\paragraph{Background and organization.}
Convexity on balanced polyhedral spaces was studied by Botero, Burgos Gil and Sombra \cite{BGS}. Botero,
Mazzon and Pille-Schneider \cite[Section~6, especially Examples~6.23 and~6.24]{BMPS} developed an intersection-theoretic variational theory
and exhibited failure of envelope orthogonality. We work throughout with the global operator of
\cite{APW}. The duality used here is related to Edwards' theorem on envelopes and Jensen measures (see
\cite[Theorem~1.1]{NW}) and to the problem of finding probability measures with prescribed
marginals studied by Strassen \cite{Strassen}. The transfer of measures in Lemma~\ref{lem:transfer}
belongs to classical balayage theory (see also \cite{Becker}). Indeed the functions $a(v-u)$,
$a\geq0$, $v\in\Adm$, form a convex cone containing the constants and closed under finite maxima.
For the last property, increase both coefficients to a common positive value by taking convex
combinations of each $v$ with $u$, then take the maximum. We include a direct proof to track the
constraint set and the mass that can stay fixed. The tropical input is the rigidity of these
transfers on the regular locus and the construction of nontrivial transfers at nonregular points.

Section~\ref{sec:relax} establishes the variational and stability results. Section~\ref{sec:fibres}
describes the inverse fibres, and Section~\ref{sec:local} connects them with the local configurations of
\cite{LiLocal}. Section~\ref{sec:generic} proves Theorems~\ref{thm:main} and~\ref{thm:perturb}. Its main
step is to make a total potential affine near a prescribed point before mixing it with a global potential
carrying an atom there. This uses positivity of global mixed measures and avoids a formula for the
analytic mass of a piecewise linear function on a singular fan. Section~\ref{sec:circles} computes both
the defect and the radius in a concrete example.

\section{The variational maximizer and the singular mass defect}\label{sec:relax}

\subsection{Energy and strict concavity}
We recall the analytic results we use. For $u\in\Adm$ set $\theta_u=\omega+\dd u$ and
\[
 E(u)=\frac{1}{d+1}\sum_{j=0}^d\int_X u\,\theta_u^j\wedge\omega^{d-j}.
\]
We use the global mixed operator of \cite[Definition~6.1 and Theorem~6.2]{APW}.
Mixed measures of continuous potentials are positive and multilinear in the corresponding
forms. The measure $M(u)$ has mass $V$, gives no mass to $X\setminus X_o$, and varies weakly under uniform
convergence \cite[Theorem~6.2, Corollary~6.5 and Theorem~6.6]{APW}.
To see the fixed-form continuity directly from the varying-form statement, fix a K\"ahler form
$\kappa$ and suppose $v_j\to v$ uniformly in $\Adm$. For each $j$ the difference
$\MA_{\omega+\kappa/j}(v_j)-M(v_j)$ is positive by mixed positivity and has mass
$\deg((\omega+\kappa/j)^d)-V\to0$. The first measure converges weakly to $M(v)$ by
\cite[Theorem~6.2(1)]{APW}, which proves the assertion.

For $u,v\in\Adm$, $f=v-u$ and
$u_t=u+tf$, the energy identities are
\begin{equation}\label{eq:var}
 \frac{d}{dt}E(u_t)=\int_X f\,dM(u_t),\qquad
 \frac{d^2}{dt^2}E(u_t)=d\int_X f\,\dd f\wedge\theta_{u_t}^{d-1}\leq0
\end{equation}
by \cite[Sections~6--7, especially Proposition~7.1]{APW}. These are polynomial identities along the segment. In particular $E$ is
increasing, $E(u+a)=E(u)+Va$ for $a\in\R$, and $|E(u)-E(v)|\leq V\|u-v\|_\infty$.

\begin{proposition}\label{prop:strict}
The energy is strictly concave modulo constants. Moreover, $u\leq v$ and $u\ne v$ imply $E(u)<E(v)$.
\end{proposition}
\begin{proof}
Suppose equality holds at an interior point of the concavity inequality on the segment
$u_t=(1-t)u+tv$. Concavity then makes $E(u_t)$ affine on $[0,1]$. For $s,t\in[0,1]$ the first
variation gives
\[
 E(u_s)=E(u_t)+\int_X(u_s-u_t)\,dM(u_t).
\]
Thus the affine upper bound for $E$ at $u_t$ is exact at $u_s$ as well. For $w\in\Adm$ and
$0<r\leq1$, applying this bound at $(1-r)u_s+rw$ yields
\[
 E((1-r)u_s+rw)-E(u_s)\leq r\int_X(w-u_s)\,dM(u_t).
\]
Divide by $r$ and let $r\downarrow0$. By \eqref{eq:var},
\[
 \int_X(w-u_s)\,dM(u_s)\leq\int_X(w-u_s)\,dM(u_t).
\]
The integral of $v-u$ is independent of the point on the segment by affineness.
Consequently $u_s$ can be replaced by $u_t$ in both integrands. Interchanging $s$ and $t$
now gives the reverse inequality. Taking differences for two choices of $w$ shows that
$M(u_s)$ and $M(u_t)$ agree on $\mathcal D=\Span\{w-w':w,w'\in\Adm\}$.

To see that these tests suffice, write each member of $\mathcal D$ as a positive multiple
of a single difference by convexity. Two such multiples can be given a common coefficient
by mixing both terms of the smaller one with the same potential. The identity
\[
 \max(a-b,c-e)=2\left(\max\left\{\tfrac{a+e}{2},\tfrac{c+b}{2}\right\}
                         -\tfrac{b+e}{2}\right)
\]
for $a,b,c,e\in\Adm$ shows that $\mathcal D$ is a vector lattice.

For $x\in X_o$, strong semipositivity \cite[Definition~5.16]{APW} gives $\chi\in\Adm$ with
$\chi+g=a+c\|z\|^2$ on a chart ball centred at $x$, where $g$ is a local reference potential,
$a$ is affine and $c>0$. In a smaller ball of radius $R$, replace $\chi$ by
$\max(\chi,a+\delta-g)$ with $0<\delta<cR^2$, keeping $\chi$ elsewhere. The two definitions agree
on a collar, so the new potential belongs to $\Adm$ by \cite[Lemma~4.13]{APW}.
Its difference from $\chi$ is a continuous bump of height $\delta$ at $x$, supported in the ball.
Such bumps separate points and vanish nowhere as a family on $X_o$. Hence
$\mathcal D\cap C_c(X_o)$ is uniformly dense in $C_0(X_o)$ by the lattice Stone--Weierstrass theorem
(adjoin constants on the one-point compactification when necessary and subtract the value at infinity).
Neither measure charges the boundary, so $M(u)=M(v)$. Uniqueness
\cite[Theorem~8.1]{APW} implies that $v-u$ is constant.

Finally, equality of energies for an ordered pair forces constancy of the
energy on the segment by monotonicity. The translation identity then gives $v=u$.
\end{proof}

\subsection{Compact constraints and stability}
Let $K\subset X_o$ be nonempty and compact. For $b\in C(K)$ impose the upper bound $b$ on $K$ and no
constraint on $X\setminus K$. The envelope $P_K(b)$ is continuous and $\omega$-psh by
\cite[Corollary~4.17]{APW}. It respects the bound, since the common local Lipschitz estimate of
\cite[Theorem~4.14]{APW} prevents upper regularization from increasing the supremum on $K$. In particular
it is the greatest admissible member of $\Adm$. Monotonicity and covariance under constants give
\begin{equation}\label{eq:contraction}
 \|P_K(b)-P_K(b')\|_{C(X)}\leq\|b-b'\|_{C(K)}.
\end{equation}
The map is concave in the pointwise order, as convex combinations of competitors are competitors for the combined bound.

Fix $p\in K$. The normalized traces and their envelopes are
\[
 \mathcal T_K=\{v|_K:v\in\Adm,\ v(p)=0\},\qquad
 \mathcal A_K=P_K(\mathcal T_K).
\]
These sets are compact in the respective uniform norms by \cite[Lemma~4.9]{LiLocal}. Indeed, normalized
psh compactness and the local Lipschitz bounds \cite[Proposition~4.22 and Theorem~4.14]{APW} give relative compactness of the traces. For an attained
trace $b$ one has $P_K(b)|_K=b$, so \eqref{eq:contraction} shows that a uniform limit of attained traces
is attained. The same equalities show that $P_K$ is an isometry from $\mathcal T_K$ onto $\mathcal A_K$.
The trace set is convex.

\begin{theorem}[Canonical maximizer]\label{thm:relaxed}
For $\mu\in\Meas(K)$ the functional
\[
 F_\mu(v)=E(v)-\int_X v\,d\mu,\qquad v\in\Adm,
\]
has a unique maximizer $u_\mu$ subject to $u_\mu(p)=0$. It is given by
\begin{equation}\label{eq:trace}
 u_\mu=P_K(b_\mu),\qquad
 b_\mu=\operatorname*{argmax}_{b\in\mathcal T_K}
 \left(E(P_K(b))-\int_K b\,d\mu\right).
\end{equation}
If $\mu_j\rightharpoonup\mu$ in $\Meas(K)$, then $u_{\mu_j}\to u_\mu$ uniformly on $X$ and
$\out(\mu_j)\rightharpoonup\out(\mu)$ on $X$.
\end{theorem}
\begin{proof}
Replacing $v$ by $P_K(v|_K)$ preserves its integral against $\mu$ and increases its energy strictly unless
it was already the envelope. The functional is unchanged by adding constants. Compactness therefore gives
a maximum in \eqref{eq:trace}, and Proposition~\ref{prop:strict} gives uniqueness. In fact the objective
on traces is strictly concave by concavity of $P_K$, monotonicity of $E$, and strict concavity of $E$ on
distinct normalized envelopes. This also recovers the continuous maximizer in \cite[Proposition~7.4]{APW}.

Every subsequence of $u_{\mu_j}$ has a further subsequence converging uniformly to some $w\in\mathcal
A_K$. Along it, $F_{\mu_j}(u_{\mu_j})\to F_\mu(w)$ by uniform convergence, fixed mass and weak
convergence. Comparison with any fixed competitor shows that $w$ maximizes $F_\mu$, hence $w=u_\mu$.
Compactness gives the asserted uniform convergence of the full sequence. Weak continuity of $M$ gives the
last assertion.
\end{proof}

The first variation and concavity show that $u\in\Adm$ maximizes $F_\mu$ precisely when
\begin{equation}\label{eq:normal}
 \int_X(v-u)\,dM(u)\leq\int_X(v-u)\,d\mu
 \qquad(v\in\Adm).
\end{equation}
In particular, any solution of \eqref{eq:ma} maximizes $F_\mu$, as in \cite[Proposition~7.5]{APW}. It follows that
\begin{equation}\label{eq:fixed}
 \mu\in\Image_K\quad\Longleftrightarrow\quad\out(\mu)=\mu.
\end{equation}
The output is independent of normalization and of the compact set used to contain $\supp\mu$. It need not
be supported in that set. The fixed point test and Theorem~\ref{thm:relaxed} recover weak compactness of
$\Image_K$ and continuity of the normalized inverse there, proved by contact comparison in
\cite[Propositions~4.10--4.11]{LiLocal}.

\begin{remark}[A uniform stability estimate]\label{rem:stability}
Whenever the indexing set is nonempty, put
\[
 \eta_K(r)=\min_{\substack{u,v\in\mathcal A_K\\\|u-v\|_\infty\geq r}}
 \left(E((u+v)/2)-\tfrac12 E(u)-\tfrac12 E(v)\right)>0
 \qquad(r>0).
\]
If $\|u_\mu-u_\nu\|_\infty\geq r$, comparison with their midpoint in both maximization problems gives
\[
 4\eta_K(r)\leq\int_K (u_\nu-u_\mu)\,d(\mu-\nu)
 \leq 2\sup_{w\in\mathcal A_K}\left|\int_Kw\,d(\mu-\nu)\right|.
\]
The supremum tends to zero as $\mu-\nu$ tends weakly to zero, by using a finite uniform net in $\mathcal
A_K$ and the mass bound. This provides a modulus without a prescribed rate.
\end{remark}

\subsection{The error on the nonregular locus}
The partial orthogonality theorem and its variational consequence in \cite[Theorem~10.2 and Corollary~10.3]{APW} give
\begin{equation}\label{eq:dom}
 \out(\mu)|_{\Reg}\leq\mu|_{\Reg}.
\end{equation}
For clarity, take $u=u_\mu$ and a nonnegative continuous $h$ compactly supported in $\Reg$. Let $v_s$ be
the envelope with continuous obstacle $u+sh$ on $X$ for $s>0$. Then $u\leq v_s\leq u+sh$, and on $\Reg$
its measure is carried by the contact set. Since $v_s=u$ off $\supp h$, maximality and concavity give
\[
 s\int_X h\,d\mu
 \geq\int_X(v_s-u)\,d\mu
 \geq E(v_s)-E(u)
 \geq\int_X(v_s-u)\,dM(v_s)
 =s\int_Xh\,dM(v_s).
\]
Divide by $s$ and use $v_s\to u$ uniformly to obtain \eqref{eq:dom}.

The regular locus $\Reg$ is open. The set $B=X\setminus\Reg$ is closed and differs from $\Sigma$ only by
the boundary, which neither the inputs nor the outputs charge. We distinguish
\[
 D(\mu)=\out(\mu)(B),\qquad
 e(\mu)=\tfrac12\|\out(\mu)-\mu\|_{\TV}.
\]

\begin{proposition}[Singular mass and variation error]\label{prop:defect}
On $\Meas(K)$, $e$ is weakly lower semicontinuous, $D$ is weakly upper semicontinuous and $0\leq e\leq D$.
At every $\mu$ with $\mu(\Sigma)=0$, both functions are weakly continuous and $e(\mu)=D(\mu)$. In
particular \eqref{eq:intro-defect} holds, even if the support of $\mu$ meets $\Sigma$.
\end{proposition}
\begin{proof}
Put $\nu=\out(\mu)$ and $\rho=\nu\wedge\mu$, the common part obtained by taking the
minimum of the two densities with respect to $\nu+\mu$. By \eqref{eq:dom},
$\rho|_{\Reg}=\nu|_{\Reg}$. Since the two measures have the same mass, the positive
part $\nu-\rho$ of $\nu-\mu$ has mass $e(\mu)$. Neither measure charges the boundary. Thus
\[
 e(\mu)=(\nu-\rho)(\Sigma)=D(\mu)-\rho(\Sigma).
\]
In particular $0\leq D(\mu)-e(\mu)\leq\mu(\Sigma)$. For weak convergence in $\Meas(K)$,
Theorem~\ref{thm:relaxed} gives weak convergence of both measures on $X$. The formula
$e(\mu)=\sup_{0\leq f\leq1,\ f\in C(X)}\int_X f\,d(\nu-\mu)$ gives lower semicontinuity.
For upper semicontinuity of $D$, apply the closed-set inequality to $B$, which includes the boundary.

Suppose $\mu_j\rightharpoonup\mu$ and $\mu(\Sigma)=0$. For either $a=e$ or $a=D$ we have
\[
 e(\mu)\leq\liminf_j e(\mu_j)\leq\liminf_j a(\mu_j)
 \leq\limsup_j a(\mu_j)\leq\limsup_j D(\mu_j)\leq D(\mu)=e(\mu).
\]
This proves continuity without any condition on $\mu_j(\Sigma)$. The solvability test now follows
from \eqref{eq:fixed}.
\end{proof}

\begin{corollary}[Finite data]\label{cor:finite}
For $S=\{p_1,\ldots,p_N\}\subset\Reg$ and $\mu=\sum_i a_i\delta_{p_i}$ of mass $V$, the maximization in
\eqref{eq:trace} takes place on a compact convex subset of $\R^N$ with first coordinate zero if $p=p_1$.
The equation is solvable precisely when $M(P_S(b_\mu))(S)=V$.
\end{corollary}
\begin{proof}
By \eqref{eq:dom}, the output gives each $p_i$ mass at most $a_i$. Equality of the sums is equivalent to
equality at every point and absence of any other mass.
\end{proof}
The finite-dimensional formulation concerns the number of trace coordinates. Evaluating the envelope and
describing its trace domain may still require a global analysis.

\section{Inverse fibres on compact constraint sets}\label{sec:fibres}

\subsection{Active Jensen measures}
Fix $u\in\Adm$, put $\nu=M(u)$ and let $C\subset X_o$ be nonempty and compact. Define
\[
 \Fibre_C(u)=\{\mu\in\Meas(C):u\text{ maximizes }F_\mu\}.
\]
By Theorem~\ref{thm:relaxed} and uniqueness for \eqref{eq:ma}, this is precisely the inverse image of
$\nu$ under $\out$ on $\Meas(C)$. In this section $C$ need not contain the support of $\nu$.

\begin{definition}\label{def:active}
Write $\Prob(C)$ for the probability measures on $C$ with the weak topology. The \emph{active Jensen
measures} for $u$ at $x\in X$ with support in $C$ are
\begin{equation}\label{eq:jensen}
 J_{u,C}(x)=\left\{\lambda\in\Prob(C):
 (v-u)(x)\leq\int_C(v-u)\,d\lambda\ \text{for every }v\in\Adm\right\}.
\end{equation}
Let $G_{u,C}$ be the graph of this correspondence in $X\times\Prob(C)$. For a nonnegative finite measure
$\gamma$ on the graph, denote its first marginal by $\gamma_X$ and its barycentre on $C$ by $\bar\gamma$,
so that
\[
 \int_C f\,d\bar\gamma=\int_{G_{u,C}}\lambda(f)\,d\gamma(x,\lambda),
 \qquad \lambda(f)=\int_C f\,d\lambda,\qquad f\in C(C).
\]
\end{definition}

The graph is compact since each inequality in \eqref{eq:jensen} is closed. Each fibre is convex, and
$\delta_x\in J_{u,C}(x)$ whenever $x\in C$. For instance, an atom of $\gamma$ with mass $a$ at
$(x,\lambda)$ replaces mass $a$ at $x$ by the measure $a\lambda$ on $C$.

\begin{lemma}[Supporting measures for the envelope]\label{lem:support}
Suppose $u=P_C(c)$ with $c=u|_C$. For every $x\in X$, $J_{u,C}(x)$ is nonempty and is the
superdifferential at $c$ of $b\mapsto P_C(b)(x)$. For every $f\in C(C)$,
\begin{equation}\label{eq:der}
 \lim_{s\downarrow0}\frac{P_C(c+sf)(x)-u(x)}{s}
 =\min_{\lambda\in J_{u,C}(x)}\lambda(f).
\end{equation}
\end{lemma}
\begin{proof}
The concave function $b\mapsto P_C(b)(x)$ is finite and $1$-Lipschitz on $C(C)$ by \eqref{eq:contraction}.
A continuous supergradient exists at every $b$ by Hahn--Banach separation of the hypograph. Monotonicity
makes this functional positive and translation covariance makes its value on $\one$ equal to one. The
Riesz representation theorem identifies it with a probability measure.

At $c$ the supporting inequality for such a measure is
\begin{equation}\label{eq:super}
 P_C(b)(x)-u(x)\leq \lambda(b-c)\qquad (b\in C(C)).
\end{equation}
Taking $b=v|_C$ and using $v\leq P_C(b)$ gives \eqref{eq:jensen}. Conversely take $v=P_C(b)$ in
\eqref{eq:jensen} and use $P_C(b)|_C\leq b$ to get \eqref{eq:super}.

Each supergradient at $c$ bounds the quotient in \eqref{eq:der} from above by $\lambda(f)$. A
supergradient $\lambda_s$ at $c+sf$ bounds it from below by $\lambda_s(f)$, by testing the supporting
inequality there at $c$. Any weak cluster point of $\lambda_s$ as $s\downarrow0$ satisfies
\eqref{eq:super} by continuity. Compactness of $\Prob(C)$ now proves the formula.
\end{proof}

When $u=P_C(u|_C)$, put $m_f(x)=\min_{\lambda\in J_{u,C}(x)}\lambda(f)$ for $f\in C(C)$.
This function is lower semicontinuous since its sublevel sets are projections of compact subsets
of $G_{u,C}$.

\begin{lemma}[Transfer between measures of equal mass]\label{lem:transfer}
Suppose $u=P_C(u|_C)$, and let $\beta$ on $X$ and $\alpha$ on $C$ be nonnegative measures of the same
finite mass. The inequality
\begin{equation}\label{eq:transfer}
 \int_X(v-u)\,d\beta\leq\int_C(v-u)\,d\alpha\qquad(v\in\Adm)
\end{equation}
holds if and only if there is a nonnegative $\gamma$ on $G_{u,C}$ with $\gamma_X=\beta$ and $\bar\gamma=\alpha$.
\end{lemma}
\begin{proof}
Integration of \eqref{eq:jensen} proves one direction. For the converse put $c=u|_C$, take $v=P_C(c+sf)$
in \eqref{eq:transfer} for $s>0$, and use $v|_C\leq c+sf$. Since the quotients in \eqref{eq:der} are
bounded by $\|f\|_\infty$, dominated convergence gives
\begin{equation}\label{eq:min}
 \int_X m_f(x)\,d\beta(x)\leq\alpha(f).
\end{equation}

Let $\mathcal B$ be the set of barycentres of nonnegative graph measures with first marginal $\beta$. It
is compact and convex in the weak topology. Indeed, the graph measures of mass $\beta(X)$ form a
weakly compact set, the marginal condition is closed, and the barycentre map is continuous since
$(x,\lambda)\mapsto\lambda(f)$ is continuous for every $f\in C(C)$. We show that it is nonempty and that
\[
 \min_{\xi\in\mathcal B}\xi(f)=\int_X m_f\,d\beta.
\]
Every member satisfies the lower bound. To attain it, partition the compact metrizable space $X$ into
finitely many Borel sets of diameter at most $1/j$, and refine this partition by the inverse images under
$m_f$ of a finite partition of $[-\|f\|_\infty,\|f\|_\infty]$ into disjoint Borel intervals of length at
most $1/j$. In each cell $A$ of positive mass choose $x_A\in A$ and a minimizer $\lambda_A\in
J_{u,C}(x_A)$. The graph measures
\[
 \gamma_j=\sum_A\beta(A)\delta_{(x_A,\lambda_A)}
\]
have first marginals converging weakly to $\beta$ and barycentres satisfying
$|\bar\gamma_j(f)-\int_X m_f\,d\beta|\leq\beta(X)/j$. A weak limit along a subsequence attains the
minimum. This construction works for every finite $\beta\geq0$, independently of
\eqref{eq:transfer}, including $\beta=0$. Now \eqref{eq:min} holds for every $f\in C(C)$, so separation from the compact convex set
$\mathcal B$ is impossible. This proves $\alpha\in\mathcal B$.
\end{proof}

\subsection{Retaining mass and computing the least cost}

\begin{theorem}[Inverse fibre and exact retention]\label{thm:fibre}
The fibre $\Fibre_C(u)$ is nonempty if and only if $u=P_C(u|_C)$. When this holds, it is the compact convex set
\begin{equation}\label{eq:fibre}
 \Fibre_C(u)=\{\bar\gamma:\gamma\geq0\text{ on }G_{u,C},\ \gamma_X=\nu\}.
\end{equation}
Its minimum on the linear functional $\mu\mapsto\mu(f)$ is $\int_X m_f\,d\nu$, with $m_f$ as in
\eqref{eq:min}. There exists a member $\mu_*$ with $\mu_*\geq\nu|_C$, and
\begin{equation}\label{eq:least}
 \min_{\mu\in\Fibre_C(u)}\|\mu-\nu\|_{\TV}=2\nu(X\setminus C).
\end{equation}
\end{theorem}
\begin{proof}
If $\mu$ belongs to the fibre, then $P_C(u|_C)\geq u$ and the integral against $\mu$ is unchanged. Strict
monotonicity of $E$ forces equality. Conversely assume the envelope identity. Apply
Lemma~\ref{lem:transfer} with $\beta=\nu$ and use \eqref{eq:normal}. The graph construction in that proof
gives nonemptiness, compactness, convexity and the minimum formula.

For $x\in C$ assign $\delta_x$ to $x$. For $\nu|_{X\setminus C}$ choose any graph measure with that first
marginal, using the same compactness construction. Their sum has barycentre $\mu_*\geq\nu|_C$. The
difference $\mu_*-\nu$ is nonnegative on $C$ and equals $-\nu$ off $C$, which gives the right side of
\eqref{eq:least}. Every measure of mass $V$ on $C$ has at least this distance from $\nu$.
\end{proof}

The minimization in \eqref{eq:least} fixes an output and varies the input in its inverse fibre. A closest
solvable measure to a given input would require a different minimization.

\begin{corollary}[Least mass moved for a fixed input]\label{cor:moved}
If $\mu\in\Fibre_C(u)$, the least mass moved off the diagonal by a representation in \eqref{eq:fibre} is
$\tfrac12\|\nu-\mu\|_{\TV}$.
\end{corollary}
\begin{proof}
A graph measure defines a coupling of $\nu$ and $\mu$ by integrating $\delta_x\otimes\lambda$ against
$\gamma(x,\lambda)$. Its diagonal mass is bounded by the mass of the common part $\rho=\nu\wedge\mu$.
Subtracting $\rho$ from both sides of \eqref{eq:normal} preserves the inequality. Lemma~\ref{lem:transfer}
applies to $\nu-\rho$ and $\mu-\rho$, which are mutually singular. Add the identity assignment on $\rho$,
supported in $C$. The off-diagonal mass is then exactly $V-\rho(X)$.
\end{proof}

\subsection{Which part of the output can move?}
The next observation strengthens \eqref{eq:dom} to a statement about individual Jensen measures. It is
useful that the argument permits noncompact support of the output in $X_o$.

\begin{proposition}[Rigidity on the regular locus]\label{prop:rigidity}
If $u=P_C(u|_C)$, then $J_{u,C}(x)=\{\delta_x\}$ for $\nu$-almost every $x\in\Reg$. In particular, when
$C\subset\Reg$ one has
\begin{equation}\label{eq:sing-transfer}
 \Fibre_C(u)=\nu|_C+
 \{\bar\gamma:\gamma\geq0\text{ on }G_{u,C},\ \gamma_X=\nu|_\Sigma\}.
\end{equation}
\end{proposition}
\begin{proof}
Choose any member of the fibre. By \eqref{eq:dom}, $\nu(\Reg\setminus C)=0$. Let $h\geq0$ be continuous on
$X$ with compact support in $\Reg$. Since $\delta_x$ is active on $C$, $m_{h|_C}(x)\leq h(x)$ there. Put
$A=C\cap\Reg$. We claim that
\begin{equation}\label{eq:regular-min}
 \int_A m_{h|_C}\,d\nu=\int_A h\,d\nu .
\end{equation}
Indeed, choose a graph measure with first marginal $\nu|_A$ attaining the integral minimum from
Lemma~\ref{lem:transfer}. Take compact sets $C_j\subset X_o$ increasing to $X_o$ with $C\subseteq C_j$.
Use this minimizing assignment on $A$, the identity on $C_j\setminus A$, and any assignment into $C$ for
the remaining measure $\nu|_{X\setminus C_j}$. All three satisfy \eqref{eq:jensen} with target $C_j$.
Their combined barycentre $\mu_j$ belongs to $\Fibre_{C_j}(u)$ by \eqref{eq:normal}. Hence \eqref{eq:dom}
gives
\[
 \int_A h\,d\nu=\nu(h)\leq\mu_j(h)
 \leq\int_A m_{h|_C}\,d\nu+\|h\|_\infty\nu(X\setminus C_j).
\]
The identity assignment on $C_j\setminus A$ contributes zero because $\nu(\Reg\setminus C)=0$. The last
term tends to zero by absence of boundary mass. This proves \eqref{eq:regular-min}.

Thus $m_{h|_C}(x)=h(x)$ for $\nu$-almost every $x\in A$. A countable family of continuous bumps with
values in $[0,1]$ suffices to test this equality. Indeed one can choose such a family so that for every
$x\in\Reg$ and every regular neighborhood of $x$, some bump equals one at $x$ and has support in that
neighborhood, using a countable basis of relatively compact open sets. At a point where all these
equalities hold, every active probability must give mass one to every neighborhood of $x$. It is therefore
$\delta_x$. Formula \eqref{eq:sing-transfer} follows by splitting the first marginal in \eqref{eq:fibre}.
\end{proof}

\begin{remark}[Finite constraints]
Assume $u=P_C(u|_C)$. For $C=\{p_1,\ldots,p_N\}$ the sets $J_{u,C}(x)$ are compact convex subsets of the
standard simplex. If also $\nu=\sum_j m_j\delta_{x_j}$ is finite atomic, \eqref{eq:fibre} is the Minkowski
sum $\sum_j m_j J_{u,C}(x_j)$, since the average of any collection of active probabilities at a fixed
$x_j$ is again active. The transfer formula \eqref{eq:sing-transfer} allows diffuse singular mass as well.
\end{remark}

\section{Local obstructions and large inverse fibres}\label{sec:local}

\subsection{A global potential with prescribed zero directions}
We recall the geometric input from \cite{LiLocal}. In a chart at $y\in\Sigma$, identify $y$ with the
vertex $0$ of its weighted tangent fan $Z_y$. Put $n_y=\dim\Span Z_y$. By \cite[Proposition~4.3]{LiLocal},
after shrinking the chart there are $\psi\in\Adm$, an affine function $a$, a scalar $b>0$, and a
nonnegative locally convex homogeneous piecewise linear function $h$ on $Z_y$ such that
\begin{equation}\label{eq:realized}
 \psi+g=a+bh,\qquad m:=M(\psi)(\{y\})>0.
\end{equation}
Here $g$ is the local reference potential. There are $s\leq n_y-d+2$ nonzero directions $z_i$ on distinct
rays and coefficients $\alpha_i>0$ with
\begin{equation}\label{eq:relation}
 h(z_i)=0,\qquad \sum_{i=1}^s\alpha_i=1,\qquad
 \sum_{i=1}^s\alpha_i z_i=0.
\end{equation}
The atom in \eqref{eq:realized} is an analytic property of the global potential.
In the proof of \cite[Proposition~4.3]{LiLocal}, the local approximants are realized at a common
positive scale on a fixed neighborhood \cite[Lemma~4.2]{LiLocal}. Their global measures carry
atoms of uniformly positive mass at flat points tending to $y$. Weak convergence gives the same
lower bound on every closed ball about $y$ in the chart and hence at $y$ itself.
No identification of singular analytic mass with Cartier degree is needed.

We also use ordered contact comparison \cite[Lemma~4.4]{LiLocal}. If $v,F\in\Adm$ and $v\leq F$, then
\begin{equation}\label{eq:contact}
 M(v)|_{\{v=F\}}\leq M(F)|_{\{v=F\}}.
\end{equation}
In particular, to preserve a lower bound for an atom it suffices to preserve the value at its centre while
raising the potential.

The centre contact for a finite envelope is proved in \cite[Proposition~4.6]{LiLocal}.
We record the consequence for an arbitrary ordered pair and all smaller radii, since the
same upper potential must serve for an entire family of Jensen measures.

\begin{lemma}[Constraints along the rays]\label{lem:rays}
Suppose $v+g=a'+b'h$ near $y$ with $v\in\Adm$, $a'$ affine and $b'>0$, and assume \eqref{eq:relation}. Let
$p_i(r)$ denote the point with coordinates $rz_i$, and take $r_0>0$ so small that all segments from $y$ to
$p_i(r_0)$ lie in this neighborhood. If $F\in\Adm$ satisfies $F\geq v$ and $F(p_i(r_0))=v(p_i(r_0))$ for
every $i$, then
\[
 F(y)=v(y),\qquad M(F)(\{y\})\geq M(v)(\{y\}),\qquad
 F(p_i(r))=v(p_i(r))\quad(0<r\leq r_0).
\]
For every compact $C\subset X_o$ containing the points $p_i(r)$ at a given such $r$,
\begin{equation}\label{eq:radial}
 \lambda_r=\sum_i\alpha_i\delta_{p_i(r)}\in J_{F,C}(y).
\end{equation}
\end{lemma}
\begin{proof}
For every $w\in\Adm$, an affine lower support of $w+g$ at $y$ remains a lower bound along each segment by
ordinary convexity there. Taking the weighted sum at the endpoints gives
\begin{equation}\label{eq:bary}
 (w+g)(y)\leq\sum_i\alpha_i(w+g)(p_i(r)).
\end{equation}
This is the radial inequality of \cite[Lemma~4.5]{LiLocal}. For $w=v$ it is an equality because $h$
vanishes on the segments. Apply it to $F$ at $r_0$. Contact at the endpoints gives $F(y)\leq v(y)$, and
the reverse inequality holds by assumption. Now use \eqref{eq:contact}. On each segment, $F+g$ is convex
and lies above the affine restriction of $v+g$ with the same endpoint values. It must coincide with that
restriction. Subtracting equality for $F$ from \eqref{eq:bary} for $w$ proves \eqref{eq:radial}.
\end{proof}

\subsection{Many regular inputs with one output}
To put all the constraints in $\Reg$, we first make a local choice of the centre. This choice is needed
only for the following construction of large inverse fibres.

\begin{lemma}\label{lem:transverse}
Every open $U\subset X_o$ meeting $\Sigma$ contains a point $y\in\Sigma$ for which the construction
\eqref{eq:realized}--\eqref{eq:relation} can be made with all $p_i(r)$ regular for sufficiently small
$r>0$.
\end{lemma}
\begin{proof}
In a finite fan chart about a point of $U\cap\Sigma$, regularity is constant along the relative interior
of each cone because the local weighted stars there are isomorphic. Choose a cone $\tau$ of greatest
dimension among the cones with nonregular relative interior, and take $y$ in that relative interior inside
$U$. In a small neighborhood of $y$ only cones containing $\tau$ occur. Thus the nonregular points there
lie in the translate of $L=\Span\tau$ through $y$. The local fan has $L$ in its lineality, since its cones
are the tangent cones of the cells containing $\tau$.

Use the quotient construction in \cite[Theorem~1.1, Lemmas~2.9--2.10 and the proof of
Proposition~4.3]{LiLocal}. In product
coordinates on the lineality space and its quotient, the constructed function has the form
\[
 h(t,z)=\sum_{j=1}^k |t_j|+h_0(z),
\]
where $h_0$ is the nonnegative function on the quotient and $k$ is the dimension of the lineality space.
The chosen directions $z_i$ satisfying $h(z_i)=0$ lie in the complementary factor. They therefore lie
outside $L$. Indeed $h$ is strictly positive at every nonzero vector in the lineality space.
In centred coordinates $rz_i\notin L$ for all $r>0$, so the points are regular for all sufficiently
small $r$. If the lineality space is zero, $L=0$ and the same argument applies directly.
\end{proof}

\begin{theorem}[One output with a large inverse fibre]\label{thm:large}
For every open $U\subset X_o$ meeting $\Sigma$ there are a compact $C\subset U\cap\Reg$, $u\in\Adm$, and a
nondegenerate compact interval $I$ such that $\Fibre_C(u)$ contains an affine homeomorphic copy of
$\Prob(I)$. Every datum in $\Fibre_C(u)$ has the same strictly positive defect and is nonsolvable. For
every integer $q\geq1$ the copy contains a $(q-1)$-simplex of data on a common finite set of regular
points.
\end{theorem}
\begin{proof}
Take $y,\psi,z_i$ as in Lemma~\ref{lem:transverse}. Fix $r_0$ as in Lemma~\ref{lem:rays}, with all
segments in $U$ and all their points except $y$ regular. Set
\[
 S_0=\{p_i(r_0):1\leq i\leq s\},\qquad
 u=P_{S_0}(\psi|_{S_0}),\qquad \nu=M(u).
\]
The envelope dominates $\psi$ and agrees with it on $S_0$. Lemma~\ref{lem:rays} gives $m_0:=\nu(\{y\})\geq
m>0$. Choose $0<r_1<r_2<r_0$, let $I=[r_1,r_2]$, and put
\[
 C=S_0\cup\bigcup_{i=1}^s\{p_i(r):r\in I\}.
\]
This is a compact subset of $U\cap\Reg$. The identity $u=P_{S_0}(u|_{S_0})$ permits a graph measure on
$G_{u,S_0}$ with first marginal $\nu-m_0\delta_y$, by the construction in Lemma~\ref{lem:transfer}. Denote
its barycentre by $\xi$, supported on $S_0$. Keep this part of the assignment fixed. For $\rho\in\Prob(I)$
set
\begin{equation}\label{eq:copy}
 \mu_\rho=\xi+m_0\int_I\lambda_r\,d\rho(r).
\end{equation}
More explicitly, let $\gamma_0$ be the graph measure just chosen, viewed on $G_{u,C}$
by extending probabilities on $S_0$ by zero. The map $T(r)=(y,\lambda_r)$ is continuous and takes
values in $G_{u,C}$ by \eqref{eq:radial}. Hence
\[
 \gamma_\rho=\gamma_0+m_0T_*\rho,\qquad
 (\gamma_\rho)_X=\nu,\qquad \bar\gamma_\rho=\mu_\rho .
\]
Integrating \eqref{eq:jensen} gives \eqref{eq:normal} for this same $u$ for every $\rho$.

The map in \eqref{eq:copy} is affine and weakly continuous since $r\mapsto\lambda_r(f)$ is continuous
for $f\in C(C)$. The compact arcs $p_i(I)$ are pairwise disjoint and avoid $S_0$. Each $p_i$ is a
homeomorphism onto its arc, on which $\mu_\rho$ restricts to $m_0\alpha_i(p_i)_*\rho$. In fact,
\[
 \|\mu_\rho-\mu_{\rho'}\|_{\TV}
 =m_0\sum_i\alpha_i\|\rho-\rho'\|_{\TV}
 =m_0\|\rho-\rho'\|_{\TV}.
\]
This gives injectivity. Compactness of $\Prob(I)$ and the Hausdorff property of $\Meas(C)$
give the claimed homeomorphism for the weak topologies. Restricting $\rho$ to probabilities on $q$ distinct radii gives the stated simplex, supported
on at most $(q+1)s$ points. Finally the common output is $\nu$, so its mass on $\Sigma$ is at least $m_0$,
whereas each input is supported in $\Reg$. Apply Proposition~\ref{prop:defect}.
\end{proof}

\begin{corollary}\label{cor:injective}
The map $\out$ is injective on the finite atomic data supported in $\Reg$ if and only if $\Reg=X_o$.
\end{corollary}
\begin{proof}
In the regular case every datum is solvable by \cite[Theorem~10.4]{APW}, so $\out$ is the identity.
Otherwise take two distinct radii in Theorem~\ref{thm:large}.
\end{proof}

\section{Local perturbations and generic nonsolvability}\label{sec:generic}

\subsection{Inserting a positive atom}
The total potential of a given solution may be strictly convex along the rays in \eqref{eq:relation}. A
convex combination with $\psi$ from \eqref{eq:realized} would then satisfy a strict inequality in
\eqref{eq:bary}, whereas contact requires equality. We first make the old total potential affine on a
smaller neighborhood. Throughout this section the centre $y$ can be \emph{any} point of $\Sigma$. Some of
the auxiliary constraints may consequently be nonregular.

\begin{lemma}[Local insertion]\label{lem:insertion}
Let $y\in\Sigma$ and let $B\Subset X_o$ be an open chart ball about $y$. Fix $\psi,h,m$ as in
\eqref{eq:realized} in a neighborhood inside $B$. For every $u\in\Adm$ and $0<\epsilon<1$ there is
$v_\epsilon\in\Adm$ such that
\begin{align}
 M(v_\epsilon)(\{y\})&\geq m(\epsilon/2)^d,\label{eq:center}\\
 M(v_\epsilon)|_{X_o\setminus B}
 &\geq(1-\epsilon)^d M(u)|_{X_o\setminus B}.\label{eq:outside}
\end{align}
Near $y$, $v_\epsilon+g$ is an affine function plus $(\epsilon b/2)h$, with $b$ from \eqref{eq:realized}.
The constant $m$ is independent of $u$ and $\epsilon$.
\end{lemma}
\begin{proof}
By strong semipositivity \cite[Definition~5.16]{APW}, there is $\chi\in\Adm$ with
\[
 \chi+g=a_0+c\|z\|^2,\qquad c>0,
\]
in a small chart at $y=0$, with $a_0$ affine. Take a closed concentric ball of radius $r$ inside this
chart and $B$, small enough for \eqref{eq:realized}. An affine lower support $\ell$ of $u+g$ at zero is a
lower bound on this whole ball by convexity along radial segments. Put
\[
 \tau=\frac{\epsilon}{2-\epsilon},\qquad
 w=(1-\tau)u+\tau\chi,\qquad L=(1-\tau)\ell+\tau a_0.
\]
Then $w+g\geq L+\tau c\|z\|^2$ on the ball, with equality at zero. Choose $0<\delta<cr^2/4$. On the ball set
\[
 W+g=\max\{w+g,L+\tau\delta\},
\]
and set $W=w$ outside. The maximum selects $w+g$ on the annulus $r/2\leq\|z\|\leq r$ and the affine
function on a neighborhood of zero. Thus $W\in\Adm$ by local gluing of maxima \cite[Lemma~4.13]{APW}.

Now form the global convex combination
\begin{equation}\label{eq:mix}
 v_\epsilon=(1-\epsilon/2)W+(\epsilon/2)\psi .
\end{equation}
The local description at the centre follows from the affine patch and \eqref{eq:realized}.
For any $a_1,a_2\in\Adm$ and $0<s<1$, the global mixed measures in \cite[Theorem~6.2]{APW}
are nonnegative and give
\[
 M((1-s)a_1+sa_2)=\sum_{j=0}^d\binom dj(1-s)^{d-j}s^j
 \theta_{a_1}^{d-j}\wedge\theta_{a_2}^j .
\]
Applying this expansion to \eqref{eq:mix} and keeping the term $j=d$ gives $M(v_\epsilon)\geq(\epsilon/2)^d M(\psi)$, proving
\eqref{eq:center}. For the other bound put
\[
 q=(\chi+\psi)/2,\qquad
 v^0=(1-\epsilon/2)w+(\epsilon/2)\psi=(1-\epsilon)u+\epsilon q,
\]
where $(1-\epsilon/2)\tau=\epsilon/2$. Applying the expansion to $v^0$ and keeping $j=0$ gives
$M(v^0)\geq(1-\epsilon)^d M(u)$. Since $W\geq w$ everywhere with equality off $B$,
we have $v_\epsilon\geq v^0$ and $X_o\setminus B\subset\{v_\epsilon=v^0\}$.
Ordered contact comparison \eqref{eq:contact} now gives \eqref{eq:outside}.
\end{proof}

Both estimates concern global measures. For $A=\varnothing$, the finite obstruction builds on
\cite[Propositions~4.6--4.7]{LiLocal}. For general $A$, the new requirement is to retain a prescribed
submeasure on $A$, even when $A$ meets $\Sigma$.

\begin{theorem}[Replacement with controlled loss of mass]\label{thm:replacement}
In the setting of Lemma~\ref{lem:insertion}, let $\mu=M(u)$ be a datum, and let $A\subset X_o\setminus B$
be compact, possibly empty. For each $0<\epsilon<1$ there exist a nonempty finite $S_\epsilon\subset
B\setminus\{y\}$ of cardinality at most $n_y-d+2$ and a nonsolvable $\mu_\epsilon\in\Meas(A\cup
S_\epsilon)$ satisfying
\begin{align}
 \mu_\epsilon&\geq(1-\epsilon)^d\mu|_A,\label{eq:mass}\\
 \|\mu_\epsilon-\mu\|_{\TV}
 &\leq 2\big[V-(1-\epsilon)^d\mu(A)\big],\label{eq:variation}\\
 \out(\mu_\epsilon)(\{y\})&\geq m(\epsilon/2)^d,\qquad \mu_\epsilon(\{y\})=0.\label{eq:atom}
\end{align}
\end{theorem}
\begin{proof}
Construct $v_\epsilon$ as in Lemma~\ref{lem:insertion}. Choose a common radius so small that the endpoints
on the rays \eqref{eq:relation} and their segments lie inside $B$ in the neighborhood where $v_\epsilon+g$
has the asserted form. Let $S_\epsilon$ consist of these endpoints. Write
\[
 C=A\cup S_\epsilon,\qquad F=P_C(v_\epsilon|_C),\qquad \nu=M(F).
\]
Then $F\geq v_\epsilon$ with equality on $C$. Lemma~\ref{lem:rays} and \eqref{eq:center} give
$\nu(\{y\})\geq m(\epsilon/2)^d$. At the same time, \eqref{eq:contact} and \eqref{eq:outside} give
\[
 \nu|_A\geq M(v_\epsilon)|_A\geq (1-\epsilon)^d\mu|_A.
\]
Here $A$ is contained in the contact set even if it meets $\partial B$.
Since $F|_C=v_\epsilon|_C$, we have $F=P_C(F|_C)$. Thus Theorem~\ref{thm:fibre} provides $\mu_\epsilon\in\Fibre_C(F)$ with
$\mu_\epsilon\geq\nu|_C$. This gives \eqref{eq:mass} and \eqref{eq:atom}, as $y\notin C$. The input and
output differ, so \eqref{eq:fixed} excludes solvability. Two measures of mass $V$ sharing a submeasure of
mass $a$ are at variation distance at most $2(V-a)$. Taking $a=(1-\epsilon)^d\mu(A)$ proves
\eqref{eq:variation}.
\end{proof}

\subsection{Regular perturbations of a fixed size}
We will use two elementary approximation facts. If $W$ is relatively compact and open in $X_o$, the
top-dimensional affine chart interiors in $W$ are dense in $\overline W$ by purity. Every datum on
$\overline W$ is therefore a weak limit of finite atomic data of the same mass at such points. Indeed, use
partitions of $\overline W$ of vanishing mesh and move the mass of each nonempty cell to a nearby point of
this dense set. Each resulting measure can in turn be approximated by smooth bumps of the same masses in
small flat balls in $W$. Both approximations stay in the same compact measure space.

\begin{proof}[Proof of Theorem~\ref{thm:perturb}]
For the prescribed $y$, choose a chart ball $B$ about $y$ with $\overline B\subset U\setminus K_0$. Take a
relatively compact open $W\subset X_o$ with $K_0\cup\overline B\subset\overline W$ and $B\subset W$, and
set $K^+=\overline W$. If $K_0\subset\overline U$, take $W=U$.

For $0<t<1$ put $\epsilon=1-(1-t)^{1/d}$, so $(1-\epsilon)^d=1-t$ and $\epsilon\geq t/d$. Apply
Theorem~\ref{thm:replacement} with $A=K_0$. Since $\mu_\epsilon\geq(1-t)\mu$, we may write
\[
 \mu_\epsilon=(1-t)\mu+t\eta,\qquad
 \eta=t^{-1}\big(\mu_\epsilon-(1-t)\mu\big)\in\Meas(K^+).
\]
The constraint set may meet $\Sigma$. Even so, \eqref{eq:atom} implies
\begin{equation}\label{eq:prior}
 e(\mu_\epsilon)\geq \out(\mu_\epsilon)(\{y\})
 \geq m\left(\frac{t}{2d}\right)^d ,
\end{equation}
because the input has no atom at $y$.

For fixed $t$ approximate $\eta$ weakly by finite atomic measures $\eta_j$ in flat interiors in $W$, or by
measures with regular smooth density there. Then $\mu_j=(1-t)\mu+t\eta_j\rightharpoonup\mu_\epsilon$ in
$\Meas(K^+)$. By lower semicontinuity in Proposition~\ref{prop:defect} and \eqref{eq:prior}, for all
sufficiently large $j$,
\[
 D(\mu_j)\geq e(\mu_j)> \frac{m}{2(2d)^d}\,t^d .
\]
Set $c=m/(2(2d)^d)$. The distance bound holds for every choice of $\eta_j$ since both
$\eta_j$ and $\mu$ have mass $V$. The strict inequality controls the error after approximation.
It gives no lower bound for the atom of the approximating output at $y$.

Fix $t$ and one of the two types of perturbation. For each allowed $\eta$ of that type the set
\[
 \{\sigma\in\Image_{K_0}: e((1-t)\sigma+t\eta)>ct^d\}
\]
is relatively weakly open by lower semicontinuity on $\Meas(K^+)$. These sets cover
$\Image_{K_0}$ by the preceding argument. This space is weakly compact by
\eqref{eq:fixed} and Theorem~\ref{thm:relaxed}, so a finite subcover gives the assertion.
\end{proof}

\subsection{Weak and total-variation density}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The set $\Image_K$ is weakly closed by \eqref{eq:fixed} and Theorem~\ref{thm:relaxed}. It is therefore
also closed in total variation.

\emph{Weak density.}
Finite atomic data at flat interior points of $U$ are weakly dense in $\Meas(K)$. Given one such datum,
leave it unchanged if it is nonsolvable. If it is solvable, apply Theorem~\ref{thm:perturb} with $K_0$ its
finite support and choose the atomic perturbation in $U$. The resulting measures are nonsolvable by
\eqref{eq:intro-defect} and tend to the given datum even in total variation as $t\downarrow0$. This proves
the first density assertion. Approximate each nonsolvable finite atomic measure by the smooth bumps
described above. Weak openness of the complement ensures that all sufficiently close approximants are
nonsolvable. This proves (i).

\emph{The atomic upper bound.}
There is nothing to prove if $\mu$ is nonsolvable. Otherwise fix $y\in U\cap\Sigma$ and a chart ball $B$
with closure in $U$ centred at $y$. Use Theorem~\ref{thm:replacement} with $A=K\setminus B$. The resulting
nonsolvable measures are supported in $K$, and
\[
 r_K(\mu)\leq 2\big[\mu(B)+(1-(1-\epsilon)^d)\mu(K\setminus B)\big].
\]
First let $\epsilon\downarrow0$ for this fixed ball. Next shrink the ball to $y$. Continuity from above
gives $r_K(\mu)\leq2\mu(\{y\})$. No uniform control of $m$ as the chart shrinks is required. Taking the
infimum proves \eqref{eq:atom-bound}. An infinite set of distinct points has infimum of singleton masses
zero for every finite measure. This proves (ii).

\emph{Inputs giving zero mass to $\Sigma$.}
Suppose $\mu(\Sigma)=0$. By inner regularity take compact $K_j\subset K\cap\Reg$ with $\mu(K_j)\to V$. Fix
a point $x\in U\cap\Reg$ and put
\[
 \mu_j=\mu|_{K_j}+(V-\mu(K_j))\delta_x .
\]
These measures have compact regular support and $\|\mu_j-\mu\|_{\TV}\leq2(V-\mu(K_j))$. For each solvable
$\mu_j$ apply Theorem~\ref{thm:perturb} with $K_0=K_j\cup\{x\}$ and $t$ small enough that the distance is
less than $1/j$. Keep an already nonsolvable $\mu_j$ unchanged. The resulting sequence consists of
nonsolvable measures compactly supported in $K\cap\Reg$ and converges to $\mu$ in variation. This proves
(iii).
\end{proof}

\begin{corollary}[Variation density within two classes]\label{cor:classes}
Under the assumptions of Theorem~\ref{thm:main}, consider either the finite atomic data in flat
chart interiors in $U$ or the regular smooth densities compactly supported in $U$.
In each class the nonsolvable members form a relatively open dense subset for total variation.
\end{corollary}
\begin{proof}
Each class is convex and every member has compact support avoiding $y\in U\cap\Sigma$.
For a solvable member apply Theorem~\ref{thm:perturb} with its support as $K_0$, choosing
$\eta_t$ in the same class, and let $t\downarrow0$. Openness follows from Theorem~\ref{thm:main}(i).
\end{proof}

\begin{corollary}\label{cor:global}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\Sigma$ is empty.
\item For every nonempty relatively compact open $U\subset X_o$, the set $\Image_{\overline U}$ has
nonempty relative weak interior in $\Meas(\overline U)$.
\end{enumerate}
If $\Sigma$ is nonempty, nonsolvable atomic data in flat interiors and nonsolvable data with regular
smooth density are each weakly dense among all data. If $\Sigma$ is infinite, nonsolvable data are dense
among all data in total variation.
\end{corollary}
\begin{proof}
For the equivalence use \cite[Theorem~10.4]{APW} and Theorem~\ref{thm:main}(i). For weak density take a
relatively compact open set containing both the original support and a nonregular point. For variation
density choose a nonregular point of arbitrarily small singleton mass and again take a relatively compact
open set containing it and the original support. Use \eqref{eq:atom-bound} on its closure.
\end{proof}
All openness statements above concern a fixed compact support set. The density conclusions do not require
uniform estimates for supports approaching $X\setminus X_o$.

\section{Two circles meeting at one point}\label{sec:circles}

The union of the two coordinate axes occurs in the counterexample to orthogonality in
\cite[Example~6.23]{BMPS}. Here we use that local model on a compact curve and compute
the relaxed error and the distance to nonsolvability for all data.

Consider two copies $X_1,X_2$ of the unit affine circle $\R/\Z$, each with weight one. Identify their
origins to form $p$, and equip a neighborhood of $p$ with the cross chart having rays $\pm e_1,\pm e_2$ in
$\R^2$. Write $A_i=X_i\setminus\{p\}$, with coordinate $0<t<1$. Then $X=X_o$ and $\Sigma=\{p\}$, since the
four rays have two independent balancing relations. Use the reference potentials $t^2/2$ on the open
intervals and $(x_1^2+x_2^2)/2$ on the cross. The differences on overlaps are affine, including at the end
where the coordinate changes from $t$ to $t-1$. These strictly convex local potentials define a K\"ahler
form, hence a strongly semipositive one by \cite[Remark~5.17]{APW}.
Subdividing both circles into at least three equal edges gives a rational simplicial structure.

For a continuous $v$ write $v_i$ for its restriction to the closed parameter interval of the $i$th circle,
with both endpoint values equal to $v(p)$. Set
\[
 H_i(t)=v_i(t)+t^2/2.
\]
Membership in $\Adm$ is equivalent to convexity of both $H_i$ on the intervals and the existence of a
lower affine support on the cross. The latter condition can be tested separately on the two axes because
their spans are independent. With finite one-sided derivatives it reads
\begin{equation}\label{eq:cross}
 H_i'(0+)+1-H_i'(1-)\geq0\qquad(i=1,2).
\end{equation}
Indeed the coefficient of $x_i$ in a supporting affine function must lie between $H_i'(1-)-1$ and
$H_i'(0+)$. An affine support at $p$ and secant bounds ensure that the derivatives are finite for
$v\in\Adm$. On a primitive interval of weight one, the local formula for a smooth total potential in \cite[Theorem~6.2(2) and Remark~8.2]{APW} is
$H_i^{\prime\prime}(t)\,dt$. With this normalization, the flat formula \cite[Lemma~4.1]{LiLocal} gives
\begin{equation}\label{eq:arc}
 M(v)|_{A_i}=H_i'',\qquad M(v)(A_i)=H_i'(1-)-H_i'(0+)\leq1
\end{equation}
with the distributional second derivative in the primitive coordinate. Indeed, the smooth case
fixes the chart factor by taking $v=0$, and in one dimension the Alexandrov measure of a convex
function is its distributional second derivative. The latter step allows arbitrary continuous
$\omega$-psh potentials.

To check the total mass directly, take on both intervals
\[
 v_i(t)=\max(0,t-\tfrac12)-t^2/2.
\]
The endpoint values are zero. Near $t=1$ the cross coordinate is $t-1$, and
$v_i(t)+(t-1)^2/2=0$. Near $t=0$ we likewise have $v_i(t)+t^2/2=0$.
Thus the total potential is locally convex and piecewise linear in every chart, so $v\in\Adm$.
It is constant in the cross chart near $p$, so its
measure vanishes there by the local formula for global piecewise linear total potentials
\cite[Theorem~6.2(2)]{APW}. On each open interval the slope jump at $1/2$ has mass one. This gives $V=2$
without computing a general singular vertex mass.

\begin{proposition}[Defect and radius at a crossing]\label{prop:circles}
For $\mu\in\Meas(X)$ put $m_i=\mu(A_i)$ and $\nu=\out(\mu)$. Then
\begin{align}
 \nu(A_i)&=\min(1,m_i),\qquad
 D(\mu)=2-\sum_{i=1}^2\min(1,m_i),\label{eq:arc-mass}\\
 e(\mu)&=\sum_{i=1}^2(m_i-1)_+.\label{eq:arc-error}
\end{align}
Consequently $\mu$ is solvable exactly when $m_1,m_2\leq1$. For solvable $\mu$,
\begin{equation}\label{eq:circle-radius}
 r_X(\mu)=2\min\{1-m_1,1-m_2\}.
\end{equation}
\end{proposition}
\begin{proof}
Write $u=u_\mu$ and $a_i=\nu(A_i)$. Equations \eqref{eq:dom} and \eqref{eq:arc} give $a_i\leq\min(1,m_i)$.
If $a_i<1$, define $k_i(t)=(t^2-t)/2$ on $X_i$ and extend it by zero on the other circle. For
$0<\epsilon<1-a_i$ the function $u+\epsilon k_i$ belongs to $\Adm$. Its curvature on $A_i$ increases by
$\epsilon\,dt$, and the left side of \eqref{eq:cross} on that axis decreases from $1-a_i$ to
$1-a_i-\epsilon$. The other axis is unchanged. Using this competitor in \eqref{eq:normal} gives
\[
 \int_{A_i} k_i\,d(\nu-\mu)\leq0.
\]
Since $k_i<0$ on $A_i$ and $\nu|_{A_i}\leq\mu|_{A_i}$, equality of the two restricted measures follows.
Thus $a_i=m_i$ when $a_i<1$, proving \eqref{eq:arc-mass}. The positive part of $\nu-\mu$ is concentrated
at $p$ and has mass $\nu(\{p\})-\mu(\{p\})=\sum_i(m_i-a_i)$. This proves \eqref{eq:arc-error} and the
solvability criterion.

For a solvable datum, every nonsolvable perturbation must increase some $m_i$ to a value strictly greater
than one. The variation cost is at least twice the least slack $1-m_i$. Conversely choose an index
attaining that least slack. The mass outside $A_i$ is $2-m_i$. Moving a submeasure of mass $1-m_i+\delta$
from there to one point in $A_i$, for $0<\delta<1$, violates the constraint and costs $2(1-m_i+\delta)$.
Let $\delta\downarrow0$.
\end{proof}

\begin{corollary}[Distance to the solvable set at a crossing]
In this example $\out(\mu)$ is a nearest solvable measure to $\mu$ in total variation, and
\[
 \min_{\sigma\in\Image_X}\|\mu-\sigma\|_{\TV}=2e(\mu).
\]
\end{corollary}
\begin{proof}
Let $A$ be the union of the arcs for which $m_i>1$. Each solvable $\sigma$ satisfies
$\mu(A)-\sigma(A)\geq\sum_i(m_i-1)_+=e(\mu)$. Equal total mass gives the lower bound.
The potential $u_\mu$ solves the equation for $\out(\mu)$, which attains the bound.
\end{proof}

For instance, prescribing masses $3/2$ and $1/2$ on the open arcs gives $D=e=1/2$. At the other extreme,
$2\delta_p$ has $D=2$ and $e=0$, and \eqref{eq:circle-radius} gives $r_X(2\delta_p)=2$. Placing the entire
mass at points of a single open arc tending to $p$ gives nonsolvable measures converging weakly to
$2\delta_p$. Thus even this centre of a solvable ball in total variation has no weak neighborhood of solvability. Along this sequence $e=1$, whereas $e(2\delta_p)=0$. If instead one unit
on each open arc tends to $p$, the data are solvable with $D=0$ and the limit has $D=2$.
Thus neither continuity assertion of Proposition~\ref{prop:defect} extends to all inputs.

\Needspace{10\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author takes responsibility for the mathematical statements, proofs, references and exposition.

\end{document}